\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{lmodern.sty}{%
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
}{}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=26mm,
            footskip=12mm]{geometry}
\usepackage{xcolor}
\definecolor{navy}{HTML}{183348}
\definecolor{accent}{HTML}{155B66}
\usepackage[unicode=true,hyperfootnotes=false,bookmarksnumbered=true,colorlinks=true,
  linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{
  pdftitle={Holomorphic automorphisms of (C*)\texttwosuperior{} preserve the logarithmic volume form up to sign},
  pdfauthor={Leandro Arosio, Anna Miriam Benini, John Erik Forn\ae{}ss, Han Peters},
  pdfsubject={An argument using special Lagrangian tori and holomorphically convex balls},
  pdfkeywords={holomorphic automorphisms, logarithmic volume, density property, Fatou-Bieberbach domains, special Lagrangian tori}
}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.6ex \@plus -.6ex \@minus -.2ex}{1.1ex \@plus .2ex}
  {\normalfont\large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-2.05ex \@plus -.4ex \@minus -.2ex}{.85ex \@plus .2ex}
  {\normalfont\normalsize\bfseries\color{navy}}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Xtor}{(\C^*)^2}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathfrak b}
\newcommand{\J}{\mathcal J}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Br}[1]{\overline{B}_{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\volc}{\dd u_1\wedge\dd u_2}
\newcommand{\hull}[1]{\widehat{#1}_{X}}
\newcommand{\kstd}{\kappa_{\mathrm{std}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\newcommand{\email}[1]{\href{mailto:#1}{\textnormal{#1}}}
\newcommand{\addressblock}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}
  \small\raggedright\textbf{\color{navy}#1}\par\smallskip\email{#2}\par
  \noindent #3
\end{minipage}\par}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\GL}{GL}

\begin{document}
\begin{center}
  \vspace{10pt}
  {\LARGE\bfseries\color{navy}Holomorphic automorphisms of $\Xtor$ preserve\\[4pt]
  the logarithmic volume form up to sign\par}
  \vspace{12pt}
  {\large Leandro Arosio \quad Anna Miriam Benini\\[3pt]
   John Erik Forn\ae ss \quad Han Peters\par}
\end{center}
\begin{abstract}
We prove that every holomorphic automorphism of $(\C^*)^2$ preserves
the logarithmic volume form up to sign. The sign is the determinant
of the induced action on first homology. It follows that $(\C^*)^2$
does not have the density property. We also prove that no Runge
Fatou--Bieberbach domain in $\C^2$ can omit both coordinate axes.
The key estimate bounds the logarithmic Jacobian at the center of
a holomorphically embedded unit ball whose smaller closed concentric
balls have holomorphically convex images. In volume coordinates we
obtain a radius bound by constructing a special Lagrangian torus of
area one through the center of the image in a compact quotient.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 32M17. Secondary 32E20, 32H02, 32M25, 32Q65.\par}
\smallskip
\noindent{\small\textit{Keywords.} Holomorphic automorphisms, logarithmic volume form,
density property, Fatou--Bieberbach domains, special Lagrangian tori.\par}
\begingroup
\renewcommand{\thefootnote}{}\footnotetext{\textit{AI disclaimer.}
This paper was produced by Astra with minimal human contribution, and verified
with Claude Fable and Opus. We are currently working on a human-written proof.}
\endgroup

\section{Introduction}\label{sec:intro}

On $X=\Xtor$ consider the logarithmic volume form
\[
             \omega=\frac{\dd z}{z}\wedge\frac{\dd w}{w}.
\]
The conjecture discussed by Forstneri\v c and Kutzschebauch immediately
after Problem~2.9 in \cite{FK} predicts that every holomorphic automorphism
of $(\C^*)^n$, $n\ge 2$, preserves the logarithmic volume form up to sign.
We consider the case $n=2$. The sign is necessary, since interchanging
the two coordinates sends $\omega$ to $-\omega$.

\begin{theorem}\label{thm:main}
Let $F$ be a holomorphic automorphism of $X$ and let
$A_F\in\GL_2(\Z)$ represent the induced action of $F$ on $H_1(X,\Z)$.
Then
\begin{equation}\label{eq:main}
                      F^*\omega=(\det A_F)\,\omega .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:fixed}
No holomorphic automorphism of $X$ has a fixed point at which both
eigenvalues of the differential have modulus less than one.
\end{corollary}

\begin{proof}
At a fixed point $p$ the coefficient of $F^*\omega$ relative to $\omega$
is $\det_{\C}\dd F_p$. By \eqref{eq:main} its modulus is one.
\end{proof}

\subsection{The density property and Fatou--Bieberbach domains}

Recall that a complex manifold has the \emph{density property} if the Lie
algebra generated by its complete holomorphic vector fields is dense
in the Lie algebra of all holomorphic vector fields for the compact-open
topology \cite[Definition~2.1]{FK}. We obtain a negative answer to
\cite[Problem~2.9]{FK} in dimension two.

\begin{corollary}\label{cor:density}
The complex manifold $\Xtor$ does not have the density property.
\end{corollary}

\begin{proof}
Let $V$ be a complete holomorphic vector field and let $\Phi_t$ be its
flow. Each $\Phi_t$ is homotopic to the identity, so Theorem~\ref{thm:main}
gives $\Phi_t^*\omega=\omega$. Differentiation at $t=0$ gives
$\mathcal L_V\omega=0$. The vector fields satisfying this identity form a
Lie subalgebra, since $\mathcal L_{[V,W]}=[\mathcal L_V,\mathcal L_W]$.
It is closed in the compact-open topology by Cauchy's estimates for first
derivatives. It is also proper, since the holomorphic vector field
$W=z^2\partial/\partial z$ satisfies
\[
  \mathcal L_W\omega
  =\dd\bigl(\iota_W\omega\bigr)
  =\dd\left(z\,\frac{\dd w}{w}\right)=z\,\omega\ne0 .
\]
Thus the Lie algebra generated by complete fields cannot be dense.
\end{proof}

A \emph{Fatou--Bieberbach domain} is a proper subdomain of $\C^2$
biholomorphic to $\C^2$.
Rosay and Rudin asked whether such a domain can omit both coordinate
axes \cite[p.~79]{RosayRudin}; see also \cite[Question~1]{Vivas}.
Equivalently, the question is whether $\mathbb{C}^2$ admits a
holomorphic embedding into~$X$.
 The Jacobian
estimate proved below gives the following obstruction. We use the
hull criterion for a Stein domain $D$ to be Runge in a Stein
manifold $Y$, namely $\widehat K_Y\subset D$ for every compact $K\subset D$.

\begin{corollary}\label{cor:fb}
No domain biholomorphic to $\C^2$ is Runge in $X$. In particular, every
Fatou--Bieberbach domain that is Runge in $\C^2$ meets at least one of
the two coordinate axes.
\end{corollary}

We prove Corollary~\ref{cor:fb} in Section~\ref{sec:reduction}.
Wold \cite{Wold} showed that Fatou--Bieberbach domains need not be
Runge in $\C^2$. Section~\ref{sec:rational} gives a stronger obstruction
in terms of rational hulls. These results do not settle the unrestricted question.

\subsection{Outline of the proof}

The proof uses complex dimension two in two ways. The real part of a
holomorphic volume form is symplectic in this dimension. Moreover, after
a change of almost complex structure, special Lagrangian surfaces become
pseudoholomorphic curves. This makes it possible to use compactness and
adjunction to control a torus passing through a prescribed point.

Section~\ref{sec:reduction} reduces Theorem~\ref{thm:main} to a bound on
the Jacobian of certain ball embeddings. Sections~\ref{sec:rotation}
and~\ref{sec:persistence} establish the persistence of the torus.
Section~\ref{sec:radius} uses its area to bound the radius of a ball
in volume coordinates. Section~\ref{sec:jac} treats variable Jacobians.

\section{Reduction to a bound for holomorphic balls}\label{sec:reduction}

Identify $X$ with $\C^2/\Z^2$ by the covering map
\[
       (Z_1,Z_2)\longmapsto
       (e^{2\pi\ii Z_1},e^{2\pi\ii Z_2}),\qquad Z_j=x_j+\ii y_j.
\]
Thus $x_j$ is defined modulo one and $y_j$ is real. Throughout the proof
we use the normalization
\begin{equation}\label{eq:omega}
 \Omega=(2\pi\ii)^{-2}\omega
       =\dd Z_1\wedge\dd Z_2=\sigma+\ii\tau .
\end{equation}
In these coordinates,
\[
 \sigma=\dd x_1\wedge\dd x_2-\dd y_1\wedge\dd y_2,\qquad
 \tau=\dd x_1\wedge\dd y_2+\dd y_1\wedge\dd x_2.
\]
Orient the real torus $T=\{y=0\}$ by $\dd x_1\wedge\dd x_2$. Then
$\int_T\Omega=\int_T\sigma=1$ and $\tau|_T=0$.

Write $B_r=\{u\in\C^2:\norm{u}<r\}$. For a compact set $K\subset X$,
its holomorphic hull in $X$ is
\[
 \hull K=\{p\in X: |h(p)|\le \max_K |h|\ \text{for all }h\in\OO(X)\}.
\]
We say that $K$ is $\OO(X)$-convex if $\hull K=K$.

\begin{definition}\label{def:admissible}
A holomorphic embedding $f\colon B_r\to X$ is \emph{admissible} if
$f(\Br{s})$ is $\OO(X)$-convex for every $0<s<r$. Its normalized
Jacobian $J_f$ is defined by $f^*\Omega=J_f\,\volc$.
\end{definition}

The first estimate uses the normalization in \eqref{eq:omega}.
In the second, any finite universal bound would suffice.

\begin{proposition}[Radius bound]\label{prop:radius}
If $S\colon B_r\to X$ is admissible and $S^*\Omega=\volc$, then
\begin{equation}\label{eq:radius}
                         \pi r^2\le 1 .
\end{equation}
\end{proposition}

\begin{proposition}[Jacobian bound]\label{prop:jac}
Every admissible embedding $f\colon B_1\to X$ satisfies
\begin{equation}\label{eq:jac}
                         |J_f(0)|\le \frac{4096}{\pi}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:jac}]
For $p\in X$, set
\[
 \B(p)=\sup\bigl\{|J_f(0)|: f\colon B_1\to X
            \text{ admissible},\ f(0)=p\bigr\}.
\]
By \eqref{eq:jac}, $\B(p)$ is finite. It is positive because small affine
balls centered at $p$ in the coordinates $(z,w)$ of $X\subset\C^2$ give
admissible embeddings. Indeed, their smaller closed concentric balls
are polynomially convex.

Every automorphism $G$ of $X$ satisfies
$G(\hull K)=\widehat{G(K)}_X$, by composition with $G$ and $G^{-1}$.
In particular, multiplicative translations preserve admissibility.
They act transitively on $X$ and preserve $\Omega$, so $\B$ is constant.

Write $F^*\Omega=J_F\Omega$. Postcomposition by $F$ bijects the
admissible embeddings centered at $p$ with those centered at $F(p)$.
Since $J_{F\circ f}(0)=J_F(p)J_f(0)$, we obtain
\[
                         \B(F(p))=|J_F(p)|\,\B(p).
\]
Thus $|J_F|\equiv 1$, and the holomorphic function $J_F$ is constant.
The deformation retraction of $X$ onto $T$ identifies its integral
cohomology ring with the exterior algebra on $H^1(X,\Z)$. Consequently
$F_*[T]=(\det A_F)[T]$. Integrating gives
\[
             J_F=\int_T F^*\Omega=\det A_F .
\]
This proves \eqref{eq:main}, since $\Omega$ is a constant multiple of $\omega$.
\end{proof}

\begin{remark}\label{rem:dynamics}
The estimate \eqref{eq:jac} also rules out the model attracting fixed
point directly. If $F(p)=p$ and $\dd F_p=\tfrac12\id$, take a small
affine embedding $f\colon B_1\to X$ centered at $p$. Each
$F^{-n}\circ f$ is admissible, whereas
$J_{F^{-n}\circ f}(0)=4^nJ_f(0)$ with $J_f(0)\ne0$.
This contradicts \eqref{eq:jac}.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:fb} assuming Proposition~\ref{prop:jac}]
Suppose that $f\colon\C^2\to D\subset X$ is a biholomorphism and $D$
is Runge in $X$. Write $f^*\Omega=J_f\,\volc$. For $s>0$ put
$K_s=f(\Br{s})$. Then $\widehat{K_s}_X\subset D$. Since $X$ is Stein,
the hull is a compact $\OO(X)$-convex set. The Oka--Weil theorem therefore
allows us to approximate $\ell\circ f^{-1}$ uniformly on this hull by
functions in $\OO(X)$ for each complex linear functional $\ell$ of norm
one. The hull inequality gives
\[
  |\ell(f^{-1}(p))|\le \max_{K_s}|\ell\circ f^{-1}|=s
        \qquad(p\in\widehat{K_s}_X).
\]
Taking the supremum over $\ell$ gives $\|f^{-1}(p)\|\le s$, so
$\widehat{K_s}_X=K_s$. Thus for every $R>0$ the map
$f_R\colon B_1\to X$, $f_R(u)=f(Ru)$, is admissible. By
Proposition~\ref{prop:jac},
\[
                    R^2|J_f(0)|=|J_{f_R}(0)|\le 4096/\pi .
\]
This contradicts $J_f(0)\ne0$ as $R\to\infty$.
Finally, if a Runge Fatou--Bieberbach domain in $\C^2$ omitted both
axes, it would lie in $X$ and be Runge there, since
$\widehat K_X\subset\widehat K_{\C^2}\cap X$ for every compact $K$
in the domain.
\end{proof}

\section{Special Lagrangian tori in a compact quotient}\label{sec:rotation}

For $L>0$ consider the compact complex torus
$Y_L=\C^2/(\Z^2+\ii L\Z^2)$ with its standard complex structure $I$.
Write $\Omega,\sigma,\tau$ for the forms induced by \eqref{eq:omega}
on $Y_L$, and set
\[
        T=\{y=0\},\qquad \A=[T]\in H_2(Y_L,\Z),\qquad
        \kappa_0=\sum_{j=1}^2\dd x_j\wedge\dd y_j .
\]

\subsection{The associated almost complex structure}
Let $\kappa$ be any K\"ahler form on $(Y_L,I)$ and set
$g(u,v)=\kappa(u,Iv)$. At each point choose a complex coframe
$\theta_j=a_j+\ii b_j$ such that $a_1,b_1,a_2,b_2$ are real
$g$-orthonormal covectors. Adjusting the phase of one covector gives
\[
       \kappa=a_1\wedge b_1+a_2\wedge b_2,\qquad
       \Omega=\lambda\,\theta_1\wedge\theta_2,\quad \lambda>0.
\]
The coefficient $\lambda$ is independent of the chosen unitary coframe
and varies smoothly with the point. Define $\J$ by
\begin{equation}\label{eq:J}
                      g(\J u,v)=\lambda^{-1}\sigma(u,v).
\end{equation}

\begin{lemma}\label{lem:planes}
The endomorphism $\J$ is an almost complex structure compatible with
$\sigma$, and $\sigma(u,\J v)=\lambda g(u,v)$. An oriented real
two-plane $P$ is a $\J$-complex line with its complex orientation if
and only if
\begin{equation}\label{eq:planes}
        \kappa|_P=0,\qquad \tau|_P=0,\qquad \sigma|_P>0.
\end{equation}
\end{lemma}

\begin{proof}
In the dual frame, $\J$ maps $a_1^\sharp$ to $a_2^\sharp$ and
$b_1^\sharp$ to $-b_2^\sharp$, with $\J a_2^\sharp=-a_1^\sharp$
and $\J b_2^\sharp=b_1^\sharp$. Thus $\J^2=-\id$, $\J$ is
$g$-orthogonal, and \eqref{eq:J} gives the metric identity.
For any unit vector $e$, the vectors $Ie,\J e,I\J e$ form an orthonormal
basis of $e^\perp$. The same coframe calculation gives
\[
       \kappa(e,\cdot)=g(Ie,\cdot),\qquad
       \tau(e,\cdot)=\lambda\,g(I\J e,\cdot).
\]
If $e\in P$, the vanishing conditions in \eqref{eq:planes} force the
second unit vector in an oriented orthonormal basis of $P$ to be
$\pm\J e$. Positivity selects $\J e$. The converse follows from
the same identities.
\end{proof}

\subsection{The prescribed point}
Conditions \eqref{eq:planes} are the special Lagrangian equations of
phase zero for $(I,\kappa,\Omega)$. The deformation theory of compact
special Lagrangians in a varying almost Calabi--Yau structure is discussed
in \cite[\ensuremath{\mathsection}5, in particular Theorem~5.3]{Joyce}. We need a version in
which the surface passes through a specified point. We prove this
directly, retaining the variable coefficient $\lambda$ throughout.

\begin{theorem}[Persistence through a prescribed point]\label{thm:persist}
Let $(\kappa_t)_{0\le t\le1}$ be a smooth family of K\"ahler forms on
$(Y_L,I)$ starting at $\kappa_0$ and satisfying
\[
                         \int_{\A}\kappa_t=0
                         \qquad(0\le t\le1).
\]
Let $\J_t$ be defined by \eqref{eq:J} for $\kappa_t$. For every
$q\in Y_L$ and every $t\in[0,1]$ there is a smooth embedded
$\J_t$-holomorphic torus in the class $\A$ passing through $q$.
Its area in the metric $\sigma(\cdot,\J_t\cdot)$ is one.
\end{theorem}

The area assertion follows from $\int_{\A}\sigma=1$. At $t=0$ the
translate $\{y=y(q)\}$ is such a torus. We will show that the set of
parameters admitting such a torus through $q$ is both open and closed.
Openness requires control of the value of an infinitesimal deformation
at a single point. Closedness requires control of degenerations of genus-one curves.

\section{Proof of the persistence theorem}\label{sec:persistence}

\subsection{A weighted equation on a two-torus}

Let $C$ be a smooth oriented Riemannian two-torus, with Hodge star $*$.
Fix $q\in C$, an integer $k\ge2$ and $0<\alpha<1$. Write
$\mathcal E^{k,\alpha}(C)$ for the Banach space of $C^{k,\alpha}$
two-forms on $C$ with integral zero.

\begin{lemma}\label{lem:linear}
For any smooth positive function $\lambda$ on $C$, the map
\begin{equation}\label{eq:operator}
\begin{aligned}
 \mathcal L_q\colon C^{k+1,\alpha}(T^*C)&\longrightarrow
              \mathcal E^{k,\alpha}(C)^2\times T_q^*C,\\
              \eta&\longmapsto
           \bigl(\dd\eta,-\dd(\lambda *\eta),\eta(q)\bigr)
\end{aligned}
\end{equation}
is an isomorphism of real Banach spaces.
\end{lemma}

\begin{proof}
We first solve the two differential equations. Given
$\mu,\nu\in\mathcal E^{k,\alpha}(C)$, solve
$\dd(*\dd u_0)=\mu$ and set $\eta_0=*\dd u_0$. With
$\eta=\eta_0+\dd u$, the second equation becomes
\begin{equation}\label{eq:elliptic}
               \dd(\lambda *\dd u)=-\nu-\dd(\lambda *\eta_0).
\end{equation}
The right-hand side has zero integral. Relative to the area form, the
operator on the left is $\diver(\lambda\nabla u)$. It is uniformly
elliptic and self-adjoint, and integration by parts shows that its kernel
consists of the constants. The elliptic solvability theorem and Schauder
regularity on the closed surface give a $C^{k+2,\alpha}$ solution,
unique up to an additive constant.

It follows that the kernel of the first two components,
\[
           E=\{\eta:\dd\eta=0,\ \dd(\lambda *\eta)=0\},
\]
maps isomorphically to $H^1(C,\R)$ by $\eta\mapsto[\eta]$. Indeed,
a closed representative of a given class can be corrected by $\dd u$
using \eqref{eq:elliptic} with $\nu=0$, and the correction is unique.
In particular $\dim_{\R}E=2$.

We claim that every nontrivial $\eta\in E$ is nowhere zero. In oriented
isothermal coordinates $\zeta=x+\ii y$, write
$\eta=a\,\dd x+b\,\dd y$ and $f=a-\ii b$. The equations for $\eta$ read
\[
          b_x-a_y=0,\qquad (\lambda a)_x+(\lambda b)_y=0 .
\]
They imply
\[
        \partial_{\bar\zeta}f
        =-\tfrac12\bigl(a\,\partial_x\log\lambda+
                         b\,\partial_y\log\lambda\bigr).
\]
Hence $c=(\partial_{\bar\zeta}f)/f$, extended by zero at the zeros
of $f$, is locally bounded and satisfies
$\partial_{\bar\zeta}f=cf$ everywhere. On a smaller disk the Cauchy
transform of a cut-off of $c$ gives a solution $u$ of
$\partial_{\bar\zeta}u=c$ in $W^{1,p}$ for any fixed $p>2$.
Thus $u$ is continuous, and $e^{-u}f$ is holomorphic by the weak
Cauchy--Riemann equation.

By this local factorization and connectedness, a nontrivial solution has
isolated zeros, each with strictly positive winding number for $f$.
The metric dual vector field $\eta^\sharp$ is represented in the same
coordinates by a positive multiple of $a+\ii b=\bar f$. Every zero of
this vector field would therefore have strictly negative index.
The Poincar\'e--Hopf theorem gives a sum of indices equal to
$\chi(C)=0$. This proves the claim.

Evaluation at $q$ is now an injection $E\to T_q^*C$ between real vector
spaces of dimension two, hence an isomorphism. Adding a unique element
of $E$ to any solution of the two equations prescribes its value at $q$.
This proves bijectivity of the bounded linear map \eqref{eq:operator}.
The bounded inverse theorem completes the proof.
\end{proof}

\subsection{Openness with a fixed point constraint}

Fix $q\in Y_L$ and let $\mathcal P_q$ be the set of parameters for which
the torus in Theorem~\ref{thm:persist} exists. Fix $t_0\in\mathcal P_q$
and one such torus $C$. Use $g,\lambda,\J$ at time $t_0$. Since
$\kappa_{t_0}|_C=0$, the $g$-normal bundle of $C$ is $NC=I(TC)$.
For a small $C^{k+1,\alpha}$ normal field $v$, let
$\iota_v\colon C\to Y_L$ be the normal graph defined by the
$g$-exponential map. Consider
\[
              \Phi(t,v)=
              \bigl(\iota_v^*\kappa_t,\ \iota_v^*\tau,\ v(q)\bigr).
\]
Each graph represents $\A$. Since both periods vanish on $\A$, the
first two components have integral zero. Thus $\Phi$ is smooth with
values in $\mathcal E^{k,\alpha}(C)^2\times N_qC$ and
satisfies $\Phi(t_0,0)=0$.

Identify a normal field $v$ with the one-form
$\eta=\kappa_{t_0}(v,\cdot)|_{TC}$. This is a real bundle isomorphism
$NC\to T^*C$. In an oriented orthonormal basis $e,\J e$ of $TC$,
write $v=aIe+bI\J e$. Then $\eta$ has components $(-a,-b)$, while
$\tau(v,\cdot)|_{TC}$ has components $\lambda(-b,a)$. It follows that
\[
                     \tau(v,\cdot)|_{TC}=-\lambda *\eta.
\]
By Cartan's formula and closedness of the two forms, the derivative
$D_v\Phi(t_0,0)$ is precisely $\mathcal L_q$ of \eqref{eq:operator},
after the same identification at $q$. In particular the derivative
of the second component includes the derivatives of $\lambda$.

Lemma~\ref{lem:linear} and the implicit function theorem give nearby
solutions with $v(q)=0$. Their graphs are embedded and remain positive
for $\sigma$ by $C^1$ closeness. Lemma~\ref{lem:planes} makes them
$\J_t$-holomorphic, and elliptic regularity makes them smooth.
This proves relative openness of $\mathcal P_q$ in $[0,1]$.

\subsection{Closedness and adjunction}

Take $t_j\in\mathcal P_q$ converging to $t$, and choose corresponding
tori $C_j$. The target $Y_L$ is compact, $\J_{t_j}\to\J_t$ smoothly,
and the metrics $\sigma(\cdot,\J_{t_j}\cdot)$ are uniformly equivalent
to a fixed metric. The tori have area one in their respective metrics.
Gromov compactness for stable curves with varying almost complex
structures \cite[Theorem~1]{IS} gives a subsequence converging to a
connected stable $\J_t$-holomorphic curve of arithmetic genus one
in class $\A$. The limit image contains $q$ by convergence of the images.

Since $\pi_2(Y_L)=0$, every sphere has zero $\sigma$-area. Every
nonconstant component has positive area and thus has genus at least
one. There must be a nonconstant component, since the total area is one.
For the dual graph $\Gamma$ and the genera $g_i$ of the normalized
components we have
\[
                            1=\sum_i g_i+b_1(\Gamma).
\]
There is therefore a unique nonconstant component, of genus one, and
it represents the full class $\A$. Any chain of constant components
attached to it maps to the image of the attaching point. Thus the
nonconstant component itself passes through $q$.

Projection onto the $x$-coordinates sends $\A$ to the fundamental
class of the real two-torus. Hence $\A$ is primitive, so the genus-one
map is simple. We have $c_1(TY_L,\J_t)=0$ because $\J_t$ is homotopic
to the constant structure $\J_0$, and $\A\cdot\A=0$ by translation.
The adjunction formula for a closed simple curve
\cite[Theorem~2.8]{Wendl} gives, with $g=1$,
\[
   2\delta=\A\cdot\A-\langle c_1(TY_L,\J_t),\A\rangle+2-2g=0.
\]
The singularity index $\delta$ vanishes precisely when the map is an
embedding. We have obtained a smooth embedded torus through $q$ at
time $t$, proving closedness. Since $0\in\mathcal P_q$, this completes
the proof of Theorem~\ref{thm:persist}. \hfill$\square$

\section{An area bound for holomorphic balls}\label{sec:radius}

Holomorphic convexity allows us to extend the Euclidean K\"ahler form
in the ball chart to a global form that is constant near the faces
of a large fundamental domain.

\subsection{Extending a K\"ahler potential}
Use the convention $\dd^c h=-\dd h\circ I$. On $X$ the function
$\rho=\norm{y}^2/2$ is a strictly plurisubharmonic exhaustion with
$\dd\dd^c\rho=\kappa_0$. Write
$\kstd=\sum_{j=1}^2\dd\operatorname{Re}u_j\wedge
\dd\operatorname{Im}u_j$ for the Euclidean K\"ahler form on $\C^2$.

\begin{lemma}\label{lem:extend}
Let $S\colon B_r\to X$ be admissible, and fix $0<s<r$. There is a smooth
strictly plurisubharmonic function $\Psi$ on $X$ such that
\[
  S^*\dd\dd^c\Psi=\kstd\quad\text{near }\Br{s},\qquad
  \dd\dd^c\Psi=M\kappa_0\quad\text{outside a compact subset of }X
\]
for some constant $M>0$.
\end{lemma}

\begin{proof}
Choose $s<b<r$, and set $K=S(\Br{s})$ and $D=S(B_b)$.
Define $\phi(S(u))=\norm{u}^2/4$ on a neighborhood of $\overline D$.
Our convention gives $S^*\dd\dd^c\phi=\kstd$.

Since $K$ is $\OO(X)$-convex, for each point of $\partial D$ there is
a global holomorphic function of modulus less than one on $K$ and
greater than one at that point. By compactness, finitely many functions
$h_1,\ldots,h_m$ suffice, with
\[
             \max_K\max_j |h_j|<1<\min_{\partial D}\max_j |h_j|.
\]
Choosing $c$ large and then $n$ large yields a strictly plurisubharmonic function
\[
                 \psi=\rho-c+\sum_{j=1}^m |h_j|^{2n}
\]
satisfying $\psi<\phi-1$ on $K$ and $\psi>\phi+1$ on $\partial D$.

For clarity, let $\chi$ be a smooth even convex regularization of
$|t|$ that agrees with $|t|$ for $|t|\ge1$ and satisfies
$|\chi'|\le1$. Then
\[
                 \mathcal M(u,v)=\tfrac12(u+v+\chi(u-v))
\]
is a smooth regularized maximum. Its convexity and the fact that its
two nonnegative first partial derivatives sum to one show that it
preserves strict plurisubharmonicity. Set $\Psi_1=\mathcal M(\phi,\psi)$
on $D$ and $\Psi_1=\psi$ outside $D$. The definitions agree near
$\partial D$, and $\Psi_1=\phi$ near $K$.

Choose $0<a_0<a_1$ with $\overline D\subset\{\rho<a_0\}$. By compactness
of the sublevel sets, we can choose $M>0$ large enough and $c'$ such that
\[
  M\rho-c'<\Psi_1-1\ \text{on }\{\rho\le a_0\},\qquad
  M\rho-c'>\Psi_1+1\ \text{on }\{\rho=a_1\}.
\]
Indeed, the difference $M(a_1-a_0)$ can exceed the oscillation of
$\Psi_1$ on $\{\rho\le a_1\}$ by more than two. Set
$\Psi=\mathcal M(\Psi_1,M\rho-c')$ on $\{\rho<a_1\}$ and
$\Psi=M\rho-c'$ elsewhere. This has both required properties.
\end{proof}

\subsection{The Euclidean area estimate}

\begin{lemma}\label{lem:monotonicity}
Let $\Sigma$ be a smooth embedded complex curve for a constant
orthogonal complex structure on $\R^4$. Suppose $\Sigma$ is relatively
closed in $B_s$, has no boundary there, and contains the origin. Then
$\Area(\Sigma\cap B_t)\ge\pi t^2$ for every $0<t<s$.
\end{lemma}

\begin{proof}
The curve is a minimal surface for the Euclidean metric. Write
$V(t)=\Area(\Sigma\cap B_t)$ and $r_0(u)=\norm{u}$. The tangential
part of the position vector has surface divergence two. The divergence
theorem and the coarea formula therefore give, for almost every $t$,
\[
 2V(t)
 = t\int_{\Sigma\cap\partial B_t}|\nabla_\Sigma r_0|\,\dd\ell
 \le t\int_{\Sigma\cap\partial B_t}|\nabla_\Sigma r_0|^{-1}\,\dd\ell
 = tV'(t).
\]
Here $|\nabla_\Sigma r_0|\le1$. The critical set of $r_0$ away from
zero has area zero, since $r_0^2$ is real analytic on the curve and
$\Delta_\Sigma r_0^2=4$. Thus coarea gives local absolute continuity of
$V$. It follows that $V(t)/t^2$ is nondecreasing. Its limit at zero is
$\pi$, since the origin is a smooth point of multiplicity one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:radius}]
Fix $s<r$ with $s>0$. Apply Lemma~\ref{lem:extend} and put
$\kappa_1=\dd\dd^c\Psi$. With $a_1$ as in its proof, choose
$L>2\sqrt{2a_1}$. The strip
\[
              \{(x,y)\in X:|y_1|<L/2,\ |y_2|<L/2\}
\]
contains $\{\rho\le a_1\}$ and maps injectively to $Y_L$. In particular
we may regard the ball chart near $S(\Br{s})$ as a chart on $Y_L$.
On a collar of every face of this strip, $\kappa_1=M\kappa_0$.
Identifying opposite faces therefore gives a smooth K\"ahler form on
$Y_L$. Only the form needs to agree across the faces. Its potential
is used inside the strip, where exactness gives $\int_T\kappa_1=0$.

The path $\kappa_t=(1-t)\kappa_0+t\kappa_1$ now satisfies the hypotheses
of Theorem~\ref{thm:persist}. At $t=1$ it gives a $\J_1$-holomorphic
torus $C$ of area one through $S(0)$. On $B_s$ we have simultaneously
\[
                     S^*\kappa_1=\kstd,\qquad S^*\Omega=\volc .
\]
Thus $\lambda=1$ in this chart, and by \eqref{eq:J} the pulled-back
almost complex structure is constant and orthogonal, with Euclidean
metric $S^*(\sigma(\cdot,\J_1\cdot))$. The inverse image of
$C\cap S(B_s)$ is relatively closed in $B_s$ and contains the origin.
Lemma~\ref{lem:monotonicity} yields
\[
             \pi t^2\le
             \Area_{\sigma(\cdot,\J_1\cdot)}(C\cap S(B_t))
             \le\int_C\sigma=1\qquad(0<t<s).
\]
Letting $t$ increase to $s$ and then $s$ increase to $r$ proves
\eqref{eq:radius}.
\end{proof}

\section{Normalization of a variable Jacobian}\label{sec:jac}

\begin{proof}[Proof of Proposition~\ref{prop:jac}]
Let $f\colon B_1\to X$ be admissible and write $f^*\Omega=J_f\,\volc$.
The function $J_f$ has no zeros. Set $m=|J_f|^{1/2}$ and fix $0<R<1$.
Choose $a\in\Br{R}$ maximizing $(R-\norm{u})m(u)$. This maximum is
positive, so $a\in B_R$. Put $\delta=(R-\norm{a})/2$. Then
\begin{equation}\label{eq:max}
  2\delta m(a)\ge Rm(0),\qquad
  P(v)=\frac{J_f(a+\delta v)}{J_f(a)},\qquad |P(v)|\le4\quad(v\in B_1).
\end{equation}
Indeed, $R-\norm{a+\delta v}\ge\delta$, so maximality gives
$m(a+\delta v)\le2m(a)$.

\medskip
\noindent\textit{A local change of coordinates.}
Since $P(0)=1$, Cauchy's estimates on complex lines through zero give
\[
        |P(v)-1|\le\frac{4\norm{v}}{1-\norm{v}}<\frac12
                     \qquad(v\in\Br{1/16}).
\]
Define a holomorphic map on $B_1$ by
\[
             H(v_1,v_2)=
             \left(v_1,\int_0^{v_2}P(v_1,\eta)\,\dd\eta\right).
\]
Its complex Jacobian determinant is $P$. For fixed $v_1$, the derivative
of the second component has positive real part on the corresponding
disk in $B_{1/16}$. Integration along line segments gives injectivity
on each such disk, hence $H$ is injective on $B_{1/16}$.

To see that $B_{1/32}\subset H(B_{1/16})$, fix $w\in B_{1/32}$
and set $v_1=w_1$. With $\rho_0=\sqrt{(1/16)^2-|w_1|^2}$, we have
on $|v_2|=\rho_0$
\[
       |H_2(w_1,v_2)-v_2|<\rho_0/2,\qquad |w_2|<\rho_0/2 .
\]
The second inequality follows from
$4|w_2|^2<(1/16)^2-4|w_1|^2\le\rho_0^2$.
Rouch\'e's theorem applied to $H_2(w_1,v_2)-w_2$ and $v_2$ yields a
solution of $H(v)=w$ in $B_{1/16}$.

Let $U\colon B_{1/32}\to B_{1/16}$ be the resulting holomorphic inverse
branch. Choose $\beta\in\C$ with $\beta^2=\delta^2 J_f(a)$ and define
\begin{equation}\label{eq:chart}
        S(u)=f\bigl(a+\delta U(u/\beta)\bigr),
                         \qquad \norm{u}<|\beta|/32 .
\end{equation}
This is an embedding. At $v=U(u/\beta)$ the coefficient of $S^*\Omega$
relative to $\volc$ equals
\[
                \frac{J_f(a+\delta v)\,\delta^2}
                     {\beta^2 P(v)}=1 .
\]

\medskip
\noindent\textit{Holomorphic convexity of the new images.}
Fix $0<s<|\beta|/32$, put $d=s/|\beta|$ and set $K_s=S(\Br{s})$.
The compact set $f(\Br{R})$ contains $K_s$ and is $\OO(X)$-convex.
Thus every point in $\widehat{K_s}_X$ has the form $f(z)$ with
$\norm{z}\le R$. Set $v=(z-a)/\delta$. We claim that every polynomial
$Q$ on $\C^2$ satisfies
\begin{equation}\label{eq:hull}
                    |Q(v)|\le\max_{\xi\in U(\Br{d})}|Q(\xi)|.
\end{equation}
Indeed, $Q((f^{-1}-a)/\delta)$ is holomorphic on the open neighborhood
$f(B_1)$ of $f(\Br{R})$. By the Oka--Weil approximation theorem on the
Stein manifold $X$, this function is a uniform limit on $f(\Br{R})$
of functions holomorphic on $X$. Applying the hull inequality for
$K_s$ to these functions and passing to the limit gives \eqref{eq:hull}.

Taking linear functionals of norm one in \eqref{eq:hull} gives
\[
                    \norm{v}\le\max_{\Br{d}}\norm{U}<1/16 .
\]
The Taylor polynomials of each component of $H$ converge uniformly on
$\Br{1/16}$, since $H$ is holomorphic on $B_1$. Consequently we may
use $Q=\ell\circ H$ in \eqref{eq:hull} for any linear functional
$\ell$ of norm one. As $H\circ U=\id$ on $B_{1/32}$, this gives
$\norm{H(v)}\le d$. Injectivity on $B_{1/16}$ implies $v=U(H(v))$.
It follows from \eqref{eq:chart} that $f(z)=S(\beta H(v))\in K_s$.
This proves $\widehat{K_s}_X=K_s$, and hence $S$ is admissible.

\medskip
\noindent\textit{The bound at the center.}
Since $|\beta|=\delta m(a)$, \eqref{eq:max} and
Proposition~\ref{prop:radius} applied to $S$ yield
\[
              \frac{\sqrt\pi\,R m(0)}{64}
                  \le\frac{\sqrt\pi\,|\beta|}{32}\le1 .
\]
Letting $R$ tend to one and squaring gives
$|J_f(0)|\le4096/\pi$. This completes the proof of
Proposition~\ref{prop:jac} and hence of Theorem~\ref{thm:main}.
\end{proof}

\clearpage
\section{An obstruction from rational convexity}\label{sec:rational}

The following necessary condition for a holomorphic embedding $\C^2\to X$
does not assume that its image is Runge.
For a compact set $K\subset\C^2$ let
\[
  h(K)=\{p\in\C^2:P(p)\in P(K)\ \text{for every polynomial }P\}
\]
be its rational hull. It is compact, since it is closed and lies in the
polynomial hull of $K$. We call $K$ rationally convex if $h(K)=K$.
For $K\subset X$, testing the two coordinate functions gives $h(K)\subset X$.

\begin{proposition}\label{prop:rational}
Let $f\colon\C^2\to X$ be a holomorphic embedding. Set $D=f(\C^2)$
and write $f^*\Omega=J_f\,\volc$. For each $R>0$ put $K_R=f(\Br{R})$.
Then
\[
   h(K_R)\subset D \quad\Longrightarrow\quad
                    R^2|J_f(0)|\le 4096/\pi .
\]
In particular, for all sufficiently large $R$ the rational hull of $K_R$
meets $X\setminus D$.
\end{proposition}

We give the two modifications of the earlier argument. The first is a
special case of the relation between rational convexity and extension of
K\"ahler forms discussed in \cite{BGS}. We include a construction that
prescribes the form near the faces of the compact quotient.

\begin{lemma}\label{lem:ratball}
The radius bound in Proposition~\ref{prop:radius} holds if, in place
of admissibility, we require $S(\Br{s})$ to be rationally convex
for every $0<s<r$.
\end{lemma}

\begin{proof}
Use $K,D,\phi,\rho$ as in Lemma~\ref{lem:extend}. For each point of
$\partial D$, rational convexity yields a polynomial vanishing there
and having no zero on $K$. Indeed, if $P(p)\notin P(K)$, then
$P-P(p)$ has this property.
By rescaling and compactness we can choose finitely many polynomials
$p_1,\ldots,p_m$ such that
\[
    \min_j |p_j|>e\ \text{on }K,\qquad
    \min_j |p_j|<e^{-2}\ \text{on }\partial D .
\]
Write $L_j=\log|p_j|^2$ and let $\mathcal M$ denote the regularized
maximum in Lemma~\ref{lem:extend}. For $a\in\{-2,0\}$ put
\[
                 H_a=\sum_{j=1}^m\mathcal M(L_j,a).
\]
Each summand is constant near the zero set of $p_j$, so it extends
smoothly there. It is plurisubharmonic by convexity and monotonicity.
Near $K$ both $H_a$ equal the pluriharmonic function $\sum_j L_j$.
Everywhere $H_0\ge H_{-2}$, and on $\partial D$ the difference is
at least two because some $L_j<-4$.

Replace the two potentials in the first gluing step by
\[
            \widetilde\phi=\phi+N H_{-2},\qquad
            \widetilde\psi=\rho-c+N H_0 .
\]
Choose $c$ so that $\rho-c<\phi-1$ on $K$, then $N>0$ so large
that $\widetilde\psi>\widetilde\phi+1$ on $\partial D$.
Both potentials are strictly plurisubharmonic. Their regularized
maximum equals $\widetilde\phi$ near $K$, where
$\dd\dd^c\widetilde\phi=\dd\dd^c\phi$, and equals $\widetilde\psi$
near $\partial D$. Extend this maximum by $\widetilde\psi$
outside $D$. The second gluing step of Lemma~\ref{lem:extend} gives a
global potential $\Psi$ on $X$ with the required behavior at infinity.
In particular, $S^*\dd\dd^c\Psi=\kstd$ near $\Br{s}$. The compact
quotient construction and the area comparison in
Section~\ref{sec:radius} now apply unchanged.
\end{proof}

\newpage
We next explain how the rational hull controls holomorphic functions
defined on a neighborhood of the hull. This will allow us to apply the
inverse map in the normalization argument.

\begin{lemma}\label{lem:rathull}
If $K\subset\C^2$ is compact and $g$ is holomorphic on an open
neighborhood $U$ of $h(K)$, then $|g(p)|\le\max_K |g|$ for every
$p\in h(K)$.
\end{lemma}

\begin{proof}
Write $\widehat K$ for the polynomial hull. For each point of the
compact set $\widehat K\setminus U$ choose a polynomial vanishing there
with minimum modulus greater than one on $K$. Finitely many of the open
sets where these polynomials have modulus less than one cover
$\widehat K\setminus U$. Denote the corresponding polynomials by
$q_1,\ldots,q_m$ and put
\[
        G(z)=(z,1/q_1(z),\ldots,1/q_m(z)).
\]
All denominators are nonzero on $h(K)$ by its definition. The polynomial
hull of $G(K)$ lies on the graph given by $q_j(z)t_j=1$. Its projection
lies in $\widehat K$, and $|t_j|\le\max_K |1/q_j|<1$ there. Thus the
projection lies in $U$. This argument includes $m=0$ with $G=\id$.

For $p\in h(K)$ and a polynomial $Q$ in the graph coordinates, write
$Q\circ G=A/B$ with $A,B$ polynomials and $B$ a product of powers of the
$q_j$. In particular, $B$ does not vanish on $h(K)$. The polynomial $A-Q(G(p))B$ vanishes at $p$,
hence also at some point of $K$. Thus $Q(G(p))\in Q(G(K))$ and
$G(p)$ lies in the polynomial hull of $G(K)$. Apply Oka--Weil to the
function $(z,t)\mapsto g(z)$ on that hull and pass to the limit in the
polynomial hull inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rational}]
Assume that $h(K_R)\subset D$. Apply the local change of coordinates
of Section~\ref{sec:jac} to $f_R(u)=f(Ru)$ on $B_1$, using a parameter
$0<b<1$ in place of the radius denoted by $R$ in that section.
This construction up to \eqref{eq:chart} uses only injectivity and the
Jacobian estimates. It yields the volume chart $S$ on $B_{|\beta|/32}$
with $|\beta|\ge b|J_{f_R}(0)|^{1/2}/2$.

For $0<s<|\beta|/32$ put $E_s=S(\Br{s})$ and $d=s/|\beta|$.
Since $E_s\subset K_R$, we have $h(E_s)\subset h(K_R)\subset D$.
For $p\in h(E_s)$ put $v=(f_R^{-1}(p)-a)/\delta$, using the inverse
of the entire embedding $f_R\colon\C^2\to D$. For every polynomial $Q$
apply Lemma~\ref{lem:rathull} to $E_s$ with
$g=Q((f_R^{-1}-a)/\delta)$ on $D$. This gives the analogue of \eqref{eq:hull},
\[
                |Q(v)|\le \max_{\xi\in U(\Br{d})}|Q(\xi)|.
\]
As in Section~\ref{sec:jac}, linear functionals give $\|v\|<1/16$,
and polynomial approximation of $\ell\circ H$ gives $\|H(v)\|\le d$.
Hence $p=S(\beta H(v))\in E_s$, proving rational convexity of $E_s$.

Lemma~\ref{lem:ratball} gives $\pi|\beta|^2/32^2\le1$. Therefore
$b^2 R^2 |J_f(0)|\le4096/\pi$. Letting $b\uparrow1$ proves the claim.
\end{proof}

\begin{remark}
Suppose that $D=f(\C^2)\subset X$ as in Proposition~\ref{prop:rational}.
Let $P$ be any polynomial without zeros on $D$. Then $D$ cannot be
Runge in $Y=\C^2\setminus\{P=0\}$. Indeed, for compact $K\subset D$ we have
$h(K)\subset Y$ by the definition of $h(K)$. Lemma~\ref{lem:rathull}
then gives $h(K)\subset\widehat K_Y$. The Runge condition would imply
$h(K_R)\subset D$ for every $R$, a contradiction. Taking $P=zw$
recovers Corollary~\ref{cor:fb}.
\end{remark}

\bigskip
\section*{Author affiliations and contact information}
\addressblock{Leandro Arosio}{arosio@mat.uniroma2.it}
{Dipartimento di Matematica, Universit\`a di Roma ``Tor Vergata'', Rome, Italy.}
\addressblock{Anna Miriam Benini}{annamiriam.benini@unipr.it}
{Dipartimento di Scienze Matematiche, Fisiche e Informatiche, Universit\`a
di Parma, Parma, Italy.}
\addressblock{John Erik Forn\ae ss}{john.fornass@ntnu.no}
{Department of Mathematical Sciences, Norwegian University of Science and
Technology (NTNU), Trondheim, Norway.}
\addressblock{Han Peters}{h.peters@uva.nl}
{Korteweg--de Vries Institute for Mathematics, University of Amsterdam,
the~Netherlands.}
\end{document}